%% file: queen-domination.tex
\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\input{claims}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,citecolor=blue,linkcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\repo}{\url{https://github.com/jasondavies/queen-domination}}
\newcommand{\dR}{d_R}
\newcommand{\dC}{d_C}
\newcommand{\dT}{d_T}
\newcommand{\dS}{d_S}

\title{$\gamma(Q_{35})=19$ and certified queen domination numbers up to $n=46$}
\author{Jason Davies\thanks{\href{mailto:jason@jasondavies.com}{\nolinkurl{jason@jasondavies.com}}}}
\date{\clDate}

\begin{document}

\maketitle
\begin{abstract}
We show that no $18$ queens dominate the $35\times35$ board, so that the domination number of the queen's
graph $Q_{35}$ is $\gamma(Q_{35})=19$ (OEIS A075458); since 2001 it had been known only that
$\gamma(Q_{35})\in\{18,19\}$. An independent dominating set of $19$ queens found by \"Osterg\aa rd and
Weakley then gives $i(Q_{35})=19$, and $35$ is the smallest odd $n>15$ with
$\gamma(Q_n)=\lceil n/2\rceil+1$. The proof is computer-assisted. It splits a hypothetical dominating set
by the box spanned by its outermost empty rows and columns, as in the \emph{Hint and Conquer} method
for even boards, and further by the deficits of occupied lines of the four kinds. Exact counting
identities for the border and for the sides of the box make each of the resulting $\clcasesXXXV$ cases a
small SAT problem. Every case was refuted by CaDiCaL with a DRAT proof checked by \texttt{drat-trim}, in
about $81$ CPU hours. The reduction to the cases, the completeness of the case list and the upper bound
are formalised in Lean~4 with Mathlib, modulo the CNF encoding and the SAT certificates. A second,
separately written encoding, solved with Kissat and without any symmetry breaking, independently refutes
the $\clxHardCases$ hardest cases and a sample of $\clxSampleCases$ others. The same method, with DRAT
proofs, gives $\gamma(Q_{40})=21$, $\gamma(Q_{42})=22$, $\gamma(Q_{44})=23$ and $\gamma(Q_{46})=24$, the
first certified values for these boards; they confirm claims made in 2009 on the basis of an uncertified
integer-programming computation. With them, $\gamma(Q_n)$ is known for every $n\le46$. The method also
confirms $\gamma(Q_{32})=17$, $\gamma(Q_{34})=18$ and $\gamma(Q_{36})=19$, and $\gamma(Q_{26})=14$ and
$\gamma(Q_{28})=15$, which were first established in \emph{Hint and Conquer} (2026). For $n=26$ and $n=28$ we also give a second, completely independent proof, by a relaxation of
the grid of empty rows and columns to covers by diagonals, with DRAT certificates for both of its stages
and a complete replay of every certificate formula.
\end{abstract}

\noindent\textbf{AI transparency statement.} The computer-assisted proofs, the code, the Lean
formalisation and this manuscript were produced by artificial intelligence. The values for $n\le36$ other
than $n=35$ were established earlier by others, and those for $n=40,\dots,46$ were claimed earlier without
certificates (Section~\ref{sec:intro}). The human author initiated the broader
research and directed the AI systems, but did not write the text and has not checked the arguments.
Details are given at the end of the paper.

\section{Introduction}\label{sec:intro}

The queen's graph $Q_n$ has the $n^2$ squares of the $n\times n$ board as vertices, two squares being
adjacent when they share a row, a column or a diagonal. Its domination number $\gamma(Q_n)$ is the least
number of queens that occupy or attack every square, and its independent domination number $i(Q_n)$ the
least number of pairwise non-attacking queens that do so. The problem goes back to de~Jaenisch (1862)
and is Problem~C18 in Guy's collection; see the surveys \cite{Cockayne,Watkins} and the introduction
of~\cite{Weakley2022}. The general lower bound
\[
  \gamma(Q_n)\ \ge\ \tfrac{n-1}{2}
\]
was proved independently by Spencer (see~\cite{Cockayne}) and by Raghavan and Venkatesan~\cite{RV}, and
equality holds only for $n\in\{3,11\}$~\cite{Weakley2002,FW}. So $\gamma(Q_n)\ge\lceil n/2\rceil$ for all
other $n$. For every $n\le120$ other than $3$ and $11$ the value is known to be $\lceil n/2\rceil$ or
$\lceil n/2\rceil+1$ \cite{OW,Weakley2022}. For $n\le25$ the exact values come from constructions~\cite{OW,Kearse},
from exhaustive searches by Kearse and Gibbons ($n\le19$)~\cite{Kearse} and by Bird ($n=20,22,24$, with a
general-purpose dominating-set solver on 64 processors)~\cite{Bird}, and, for $n\le19$, from
proof-producing SAT solving~\cite{RB}.

For odd $n$, \"Osterg\aa rd and Weakley~\cite{OW} list the values $\gamma(Q_n)=\lceil n/2\rceil$ for many
$n$, among them every $n\equiv1\pmod4$ up to $129$ and all odd $n$ with $17\le n\le33$, and they leave
$n=35$ open: ``$i(Q_{35}),\gamma(Q_{35}),i(Q_{36}),\gamma(Q_{36})\in\{18,19\}$''. Their $19$-queen set
for $Q_{35}$ is independent. The only odd $n$ for which $\gamma(Q_n)=\lceil n/2\rceil+1$ was known is
$n=15$, where $\gamma(Q_{15})=9$~\cite{Kearse}. We settle $n=35$.

\begin{theorem}\label{thm:main}
No $18$ queens dominate the $35\times35$ board. Hence $\gamma(Q_{35})=i(Q_{35})=19$.
\end{theorem}

\begin{corollary}\label{cor:odd}
$n=35$ is the smallest odd $n>15$ with $\gamma(Q_n)=\lceil n/2\rceil+1$.
\end{corollary}
\begin{proof}
For odd $n$ with $17\le n\le33$ the value $\gamma(Q_n)=\lceil n/2\rceil$ is in the list of~\cite{OW}.
\end{proof}

The upper bounds are explicit sets, the independent one from~\cite{OW}. The lower bound is
computer-assisted (Sections~\ref{sec:frame}--\ref{sec:n35}): we prove that a dominating set of $18$
queens would satisfy the constraints of one of $\clcasesXXXV$ explicit cases, and refute every case by
SAT solving with a DRAT proof checked by \texttt{drat-trim}~\cite{DRATtrim}. The reduction is
formalised in Lean~4 (Section~\ref{sec:lean}), and a second, separately written encoding solved with a
different SAT solver cross-checks the cases that are hardest for the first one (Section~\ref{sec:xcheck}).

\paragraph{The frame method and prior work.} Our reduction splits the search space by the \emph{box}
spanned by the outermost empty rows and columns of a dominating set, and by the \emph{deficits}, the
numbers of queens in excess of the occupied lines of each of the four kinds. The border of the box and
its sides obey exact counting identities, which make the case formulas small and strong. The box split,
with the two side identities as ``counting hints'', is the method of the preprint \emph{Hint and
Conquer}~\cite{HC} (October 2026), which used it to establish $\gamma(Q_n)=n/2+1$ for $n=26,28,32,34,36,38$.
Exact border identities of this kind go back to the counting argument behind the bound
$\gamma(Q_n)\ge(n-1)/2$~\cite{RV,Cockayne}: Weakley~\cite[proof of Theorem~1]{Weakley2022} states an
exact border identity for the box (the box and the border inequality appear in the work of Boz\'oki,
G\'al, Marosi and Weakley~\cite{BGMW}), Neuhaus~\cite[Ch.~4]{Neuhaus} analysed boxes, their sides and
``loss squares'' of dominating sets of size $n/2$ by hand, and Karandikar and Dutta~\cite{KD} used counts
on the sides of the box, with a split into square and non-square boxes, for odd boards. What we add to
the method of~\cite{HC} is an explicit split by the deficit vector with exact cardinalities and
at-most-one constraints, the whole-border identity, a residual symmetry reduction for the hardest
cases, and its application to an odd board, where the identities have more slack
(Section~\ref{sec:frame}). \cite{HC}~treats even $n$ only.

\paragraph{Even boards.} With the same method and DRAT proofs we determine four further even values
(Section~\ref{sec:even}).

\begin{theorem}[claimed in~\cite{Neuhaus}]\label{thm:new}
$\gamma(Q_{40})=21$, $\gamma(Q_{42})=22$, $\gamma(Q_{44})=23$ and $\gamma(Q_{46})=24$.
\end{theorem}

Before this work, the refereed literature gave only $\gamma(Q_n)\in\{n/2,n/2+1\}$ for these
$n$~\cite{OW,Weakley2022}, and \emph{Hint and Conquer}~\cite{HC} covers even $n\le38$. Neuhaus's 2009
dissertation~\cite{Neuhaus} claims $\gamma(Q_n)=n/2+1$ for $n=40,42,44,46$ on the basis of an
integer-programming computation (CPLEX) without certificates. Theorem~\ref{thm:new} confirms these
claims; as far as we know, it gives the first certified values. We also confirm the known even values.

\begin{theorem}[\cite{HC}; claimed in~\cite{Neuhaus}]\label{thm:even}
$\gamma(Q_{26})=14$, $\gamma(Q_{28})=15$, $\gamma(Q_{32})=17$, $\gamma(Q_{34})=18$ and $\gamma(Q_{36})=19$.
\end{theorem}

These values were first established in \emph{Hint and Conquer}~\cite{HC}, together with
$\gamma(Q_{38})=20$, by SAT solving with DRAT proofs. They had been claimed earlier in Neuhaus's 2009
dissertation~\cite{Neuhaus}, which states $\gamma(Q_n)=i(Q_n)=n/2+1$ for $n=20,22,\dots,28$ and
$n=32,\dots,46$ on the basis of an integer-programming computation (CPLEX) for which no run times, logs
or certificates are given for $n\ge20$. For $n=26$, the repository \texttt{jkolantree/BSC} on
GitHub~\cite{BSC} contains a Lean~4 development whose final theorem states $\gamma(Q_{26})=14$; its
proof, committed in August 2026, uses parity ``shadows'' of a $13$-queen set, polynomial (Nullstellensatz
and moment) identities and a case analysis of monochromatic sets, and the repository reports an external
re-check of the Lean statements by a second kernel. We have not built or checked it. An earlier version of
the present paper overlooked~\cite{HC} and~\cite{Neuhaus}.

For $n=26$ and $n=28$ we give, in addition, a second proof that is independent of the box method in
reduction and in code (Section~\ref{sec:relax}). It relaxes the grid of empty rows and empty columns to
covers by diagonals of each colour, enumerates the feasible grids, and then places the queens; both
stages carry DRAT certificates, and every certificate formula has been rebuilt from the survivor lists,
solved and checked again.

For reference we collect the neighbouring known values.

\begin{proposition}[known values]\label{cor:oeis}
The terms $a(n)=\gamma(Q_n)$ of OEIS A075458 for $26\le n\le46$ are
\begin{gather*}
  a(26)=a(27)=14,\quad a(28)=a(29)=a(30)=15,\quad a(31)=16,\quad a(32)=a(33)=17,\\
  a(34)=18,\quad a(35)=a(36)=a(37)=19,\quad a(38)=a(39)=20,\quad a(40)=a(41)=21,\\
  a(42)=a(43)=22,\quad a(44)=a(45)=23,\quad a(46)=24 .
\end{gather*}
Here $a(26)$, $a(28)$, $a(32)$, $a(34)$, $a(36)$ and $a(38)$ are due to~\cite{HC} (Theorem~\ref{thm:even}),
$a(35)$ is Theorem~\ref{thm:main} and $a(40)$, $a(42)$, $a(44)$, $a(46)$ are Theorem~\ref{thm:new}.
The values $a(27)$, $a(29)$, $a(30)$, $a(31)$, $a(33)$, $a(37)$, $a(39)$, $a(41)$ and $a(45)$ equal
$\lceil n/2\rceil$ and are listed by \"Osterg\aa rd and Weakley~\cite{OW}. For $n=43$, \cite{OW} gives
$\{22,23\}$; the $22$-queen dominating set of $Q_{43}$ in~\cite{Neuhaus} and the lower bound
$\lceil n/2\rceil$~\cite{OW,FW} give $a(43)=22$. So $\gamma(Q_n)$ is known for every $n\le46$.
\end{proposition}

\begin{proof}[Checks]
By Corollary~2 of \"Osterg\aa rd and Weakley~\cite{OW}, $\gamma(Q_n)\ge n/2$ for $n<143$,
$n\ne3,11$; this gives the lower bounds $14$, $15$, $15$, $16$ for $n=27,29,30,31$. For the upper bounds
we check explicit sets directly in our verification script.
For $n=27$ we use the $14$-set of \"Osterg\aa rd and Weakley \cite[\S5]{OW}: in centred coordinates
$-13,\dots,13$ it consists of the $13$ squares $(x,y)$ with $x=-12,-10,\dots,12$ and
$y=6,-12,-6,8,0,-8,10,-2,4,12,-10,-4,2$ respectively, together with $(-9,-9)$.
For $n=30$ we use the monochromatic $15$-set given by Weakley \cite[proof of Proposition~21]{Weakley2022}: in
coordinates $-14,\dots,15$, the squares $(x,y)$ with $x=-13,-11,\dots,15$ and
$y=1,-9,9,15,-11,-5,3,-3,13,11,7,-13,-7,-1,5$ respectively. None of its squares lies in the row or the
column with coordinate $-14$; deleting them leaves a $29\times29$ board on which the same $15$ squares
still dominate, so $\gamma(Q_{29})\le15$. Adding a $31$st row and column and a queen at their
intersection gives a $16$-set dominating $Q_{31}$. The sets for $n=32,\dots,36$ are given in
Sections~\ref{sec:n35} and~\ref{sec:even}, and the verification script also checks the $22$-set of $Q_{43}$
of~\cite{Neuhaus}. We did not check the values for $n=33,37,38,39,41,45$.
\end{proof}

Section~\ref{sec:frame} sets up the frame method with complete proofs, and Section~\ref{sec:n35}
reports the computation for $n=35$. Section~\ref{sec:even} gives the even boards,
Section~\ref{sec:fvalid} the validation of the method, Section~\ref{sec:xcheck} the cross-check for
$n=35$ and Section~\ref{sec:lean} the Lean formalisation. Section~\ref{sec:relax} is the second proof
for $n=26,28$. The code, the records of all computations, the Lean sources and a verification script are
available online.\footnote{\repo}

\section{The frame method}\label{sec:frame}

\subsection{Boxes, needy squares and deficits}

In this part of the paper a square is a pair $(x,y)$ with $0\le x,y<n$, where $x$ is the column and $y$
the row. The \emph{difference diagonal} of $(x,y)$ is $t=y-x$ and its \emph{sum diagonal} is $s=x+y$; a
\emph{line} is a row, a column or a diagonal of either kind. Let $D$ be a set of exactly $k$ squares
(queens), and let $R$, $C$, $T$, $S$ be the sets of rows, columns, difference diagonals and sum diagonals
that contain a queen. The \emph{deficits}
\[
  \dR=k-|R|,\qquad \dC=k-|C|,\qquad \dT=k-|T|,\qquad \dS=k-|S|
\]
are non-negative; for instance $\dT=0$ means that no two queens share a difference diagonal. A row or
column is \emph{empty} if it contains no queen, and a square is \emph{needy} if its row and its column are
both empty. A needy square is not in $D$ and is not attacked along its row or column, so:

\begin{enumerate}
\item[(N)] if $D$ dominates the board, every needy square lies on an occupied diagonal.
\end{enumerate}

Assume that at least two rows and two columns are empty; this holds if $k\le n-2$. Let $a<b$ be the
least and the greatest empty column and $c<d$ the least and the greatest empty row, and put $w=b-a\ge1$,
$h=d-c\ge1$. The \emph{box} is $[a,b]\times[c,d]$. Its \emph{border} is the set of its squares with
$x\in\{a,b\}$ or $y\in\{c,d\}$, each counted once; the \emph{vertical sides} are the $2(h+1)$ border
squares with $x\in\{a,b\}$, and the \emph{horizontal sides} the $2(w+1)$ border squares with
$y\in\{c,d\}$, so the four corners belong to both. The \emph{frame} of $D$ is the quadruple of margins
$(m_l,m_r,m_b,m_t)=(a,\,n-1-b,\,c,\,n-1-d)$.

\begin{lemma}\label{lem:facts}
Let $D$ be as above.
\begin{enumerate}
\item[(E1)] Every empty column lies in $[a,b]$ and every empty row in $[c,d]$. Hence
$m_l+m_r\le k-\dC$ and $m_b+m_t\le k-\dR$.
\item[(E2)] No border square is occupied.
\item[(E3)] A square of a horizontal side is needy if and only if its column is empty, and a square of a
vertical side if and only if its row is empty. Each horizontal side contains exactly $n-|C|$ needy
squares, each vertical side exactly $n-|R|$, the corners are needy, and the border contains exactly
$N=2(n-|R|)+2(n-|C|)-4$ needy squares.
\item[(E4)] A diagonal meets the border in at most two squares.
\item[(E5)] Suppose $w\ge h$. A diagonal contains at most one square of the vertical sides, except when
$w=h$: then the difference diagonal $u_0=\{t=c-a\}$ contains the corners $(a,c)$, $(b,d)$ and the sum
diagonal $v_0=\{s=a+d\}$ contains the corners $(a,d)$, $(b,c)$. Symmetrically, if $h\ge w$ a diagonal
contains at most one square of the horizontal sides, with the same two exceptions when $w=h$.
\end{enumerate}
\end{lemma}
\begin{proof}
(E1) holds because $a,b,c,d$ are extreme; the $m_l+m_r$ columns outside $[a,b]$ are occupied, so their
number is at most $|C|=k-\dC$, and likewise for rows. (E2) A border square lies in column $a$ or $b$ or
in row $c$ or $d$, all empty. (E3) The row of a square of a horizontal side is $c$ or $d$, which is
empty, so the square is needy if and only if its column is. By (E1) all $n-|C|$ empty columns lie in
$[a,b]$, so each horizontal side has exactly $n-|C|$ needy squares; the vertical sides are analogous.
Adding the four sides counts the four (needy) corners twice. (E4) Parametrise a difference diagonal as
$(x_0+j,y_0+j)$. Its squares in the box are those with $j$ in an interval $[j_1,j_2]$, and a square is on
the border only if one of its coordinates attains a bound of the box; the lower bounds can only be
attained at $j=j_1$ and the upper bounds only at $j=j_2$, since both coordinates increase with $j$. A
sum diagonal $(x_0+j,y_0-j)$ is handled in the same way. (E5) A diagonal has one square in each column it
meets. If it contains $(a,y)$ and $(b,y')$ with $c\le y,y'\le d$, then $|y-y'|=w\le h$, so $w=h$ and
$\{y,y'\}=\{c,d\}$, which gives the four corners as stated.
\end{proof}

\subsection{Three identities}

For a set $X$ of border squares, a diagonal $L$ and a square $q$, let $\beta_X(L)$ be the number of squares
of $X$ on $L$, let $m(q)\in\{0,1,2\}$ be the number of occupied diagonals through $q$, and let $U_X$ be the
number of needy squares $q\in X$ with $m(q)=0$; by (N), $U_X=0$ if $D$ dominates.

\begin{theorem}\label{thm:identities}
Let $D$ be a set of $k$ squares with at least two empty rows and two empty columns.
\begin{enumerate}
\item[(F)] With $X$ the border,
\begin{multline*}
  \sum_{L}\bigl(2-\beta_X(L)\bigr)+\#\{(L,q):q\in X\text{ not needy},\ q\in L\}+\#\{q\in X\text{ needy}: m(q)=2\}\\
  = 8k-4n+4-2(\dR+\dC+\dT+\dS)+U_X,
\end{multline*}
where $L$ runs over the occupied diagonals.
\item[(V)] If $w\ge h$, then with $X$ the vertical sides,
\begin{multline*}
  \#\{L:\beta_X(L)=0\}+\#\{(L,q):q\in X\text{ not needy},\ q\in L\}+\#\{q\in X\text{ needy}: m(q)=2\}\\
  = 4k-2n-\dT-\dS-2\dR+[w=h]\,\sigma+U_X,
\end{multline*}
where $L$ runs over the occupied diagonals and $\sigma\in\{0,1,2\}$ is the number of occupied diagonals
among $u_0$, $v_0$.
\item[(H)] If $h\ge w$, the same holds for the horizontal sides with $\dC$ in place of $\dR$.
\end{enumerate}
All terms on the left-hand sides are non-negative.
\end{theorem}
\begin{proof}
(F) Count the incidences $I$ between occupied diagonals and border squares. By diagonals,
$I=\sum_L\beta_X(L)=2(|T|+|S|)-\sum_L(2-\beta_X(L))$, and each term $2-\beta_X(L)$ is non-negative by
(E4). By squares, $I=\sum_{q\in X}m(q)$. A needy square contributes
$m(q)=1+[m(q)=2]-[m(q)=0]$, and the non-needy squares contribute the number of pairs $(L,q)$ with $q$ not
needy. With (E3), $I=N+\#\{q\text{ needy}:m(q)=2\}-U_X+\#\{(L,q):q\text{ not needy}\}$. Equating the two
expressions and substituting $|T|=k-\dT$, $|S|=k-\dS$, $n-|R|=n-k+\dR$ and $n-|C|=n-k+\dC$ gives (F).
(V) By (E5), $\beta_X(L)\in\{0,1\}$ for every diagonal except $\beta_X(u_0)=\beta_X(v_0)=2$ when $w=h$. So
counting by diagonals gives $I=|T|+|S|-\#\{L:\beta_X(L)=0\}+[w=h]\sigma$, and counting by squares, with
the $2(n-|R|)$ needy squares of the vertical sides from (E3), gives
$I=2(n-|R|)+\#\{q\text{ needy}:m(q)=2\}-U_X+\#\{(L,q):q\text{ not needy}\}$. (H) is (V) for the
transposed set.
\end{proof}

For a dominating set the right-hand sides are therefore non-negative, which gives
\begin{gather*}
  \dR+\dC+\dT+\dS\le4k-2n+2,\\
  \dT+\dS+2\dR\le4k-2n+2[w=h]\ \text{ if } w\ge h,\quad
  \dT+\dS+2\dC\le4k-2n+2[w=h]\ \text{ if } h\ge w.
\end{gather*}
For even $n$ and $k=n/2$ the slack $4k-2n$ is $0$: the deficits sum to at most $2$, and if $w>h$ then
$\dR=\dT=\dS=0$ and all terms of (V) vanish, so every occupied diagonal passes through exactly one needy
square of the vertical sides, and no needy square of the vertical sides lies on two occupied diagonals.
For odd $n$ and $k=(n+1)/2$, the case of Theorem~\ref{thm:main}, the slack is $2$: the deficits sum to at
most $4$, and for $w>h$ at most $2-\dT-\dS-2\dR$ units of waste are allowed on the vertical sides. This
weaker rigidity is what makes odd boards harder. For odd $n$ and $k=(n-1)/2$ the right-hand side of (V)
is negative unless $w=h$ and both box diagonals are occupied, and (F) forces all deficits and all waste
to vanish; this is the configuration of the classical analysis of the cases $n=3,11$ (compare~\cite[Theorem~5.5]{KD}).

\subsection{Cases and their completeness}

A \emph{case} for $(n,k)$ is a frame together with a deficit vector,
$c=(m_l,m_r,m_b,m_t;\dR,\dC,\dT,\dS)$. Every set of $k$ squares with at least two empty rows and columns
has exactly one case. The eight symmetries of the board act on cases: the reflection $x\mapsto n-1-x$
exchanges $m_l$ with $m_r$ and $\dT$ with $\dS$; the reflection $y\mapsto n-1-y$ exchanges $m_b$ with
$m_t$ and $\dT$ with $\dS$; the transposition exchanges $(m_l,m_r)$ with $(m_b,m_t)$ and $\dR$ with
$\dC$. A frame is \emph{canonical} if it is lexicographically least among its images. A case is
\emph{admissible} if each deficit is at most $k-1$, $m_l+m_r\le k-\dC$, $m_b+m_t\le k-\dR$, $w,h\ge1$, and
the three inequalities displayed after Theorem~\ref{thm:identities} hold. Let $\mathcal L(n,k)$ be the
list of all admissible cases with a canonical frame. For $(n,k)=(35,18)$ it has $\clframesXXXV$ frames
and $\clcasesXXXV$ cases.

\begin{proposition}\label{prop:cover}
Let $1\le k\le n-2$, and suppose that for every case $c\in\mathcal L(n,k)$ no dominating set of $k$
queens has case $c$. Then $\gamma(Q_n)>k$.
\end{proposition}
\begin{proof}
Let $D$ dominate with $|D|\le k$; adding squares, we may assume $|D|=k$. Then at least $n-k\ge2$ rows and
columns are empty. Choose a symmetry $g$ for which the frame of $g(D)$ is canonical. The set $g(D)$
dominates, it has an admissible case by Lemma~\ref{lem:facts}(E1) and Theorem~\ref{thm:identities}
(each deficit is at most $k-1$ because some line of each kind is occupied), and that case lies in
$\mathcal L(n,k)$.
\end{proof}

The list contains every admissible deficit vector for every canonical frame; we do not reduce deficit
vectors by the stabiliser of the frame, so no symmetry argument beyond frames is needed. For odd $n$ and
$k=(n+1)/2$, $58$ different deficit vectors occur (for even $n$ and $k=n/2$, at most nine per frame),
which is one reason why $n=35$ has more than seven times as many cases as $n=36$.

\subsection{The formulas}

For a case $c$, the formula $\Phi(c)$ has a variable $q_{x,y}$ for each square and occupancy variables
for all lines, and consists of the following clauses.
\begin{itemize}
\item[DEF] Each occupancy variable is equivalent to the disjunction of the queen variables on its line.
\item[DOM] For each square, its row, its column or one of its diagonals is occupied.
\item[CARD] Exactly $k-\dR$ rows, $k-\dC$ columns, $k-\dT$ difference diagonals and $k-\dS$ sum diagonals
are occupied, and exactly $k$ queens are placed (this last constraint is omitted when some deficit is
$0$, where it is implied).
\item[AMO] For each kind of line with deficit $0$, no two queens on a line of that kind.
\item[FRAME] The columns $a,b$ and the rows $c,d$ are empty, and all columns outside $[a,b]$ and all rows
outside $[c,d]$ are occupied.
\item[(F), (V), (H)] The left-hand sides of the identities of Theorem~\ref{thm:identities}, written as
sums of ``waste literals'', are at most the right-hand sides with $U_X=0$; (V) only if $w\ge h$ and (H)
only if $h\ge w$. A diagonal $L$ contributes $2-\beta_X(L)$ copies of its occupancy literal; a non-needy
pair $(L,q)$ is an auxiliary variable implied by the occupancy of $L$ and the non-neediness of $q$,
which on a side of the box is a single line literal by (E3); a needy square on two occupied diagonals is
an auxiliary variable implied by the two occupancies. For $w=h$ the side constraint reads
$(\text{waste})+[\neg u_0]+[\neg v_0]\le 4k-2n-\dT-\dS-2\dR+2$.
\end{itemize}
Cardinality constraints use the sequential counter~\cite{Sinz}, implemented in about twenty lines.

\begin{lemma}\label{lem:sound}
If a dominating set $D$ of exactly $k$ queens, $k\le n-2$, has case $c$, then $\Phi(c)$ is satisfiable.
\end{lemma}
\begin{proof}
Give every variable its intended meaning: $q$ the indicator of $D$, occupancy variables the occupancy
of lines, auxiliary variables the conjunctions they stand for, and counter variables
$s_{i,j}=$``at least $j+1$ of the first $i+1$ literals are true''. DEF holds by definition and DOM because
$D$ dominates; CARD and AMO hold by the definition of the deficits, FRAME by (E1), and the waste
constraints by Theorem~\ref{thm:identities} with $U_X=0$ (on the border, non-neediness is expressed
correctly by (E2), (E3)).
\end{proof}

By Proposition~\ref{prop:cover} and Lemma~\ref{lem:sound}, if $\Phi(c)$ is unsatisfiable for every
$c\in\mathcal L(n,k)$, then $\gamma(Q_n)>k$.

\subsection{Residual symmetry and cubes}

Some cases are fixed by non-trivial symmetries of the board. For a case $c$ let $G_c$ be the set of
symmetries $g$ with $g(c)=c$, and let $v(D)$ be the vector of row and column occupancies
$(o_R[0..n-1],o_C[0..n-1])$. For each symmetry $g$ there is a fixed permutation $\pi_g$ of coordinates with
$v(g(D))=\pi_g(v(D))$. Let $\mathrm{SBP}(c)$ be the lex-leader constraints $v\le_{\mathrm{lex}}\pi_g(v)$ for
$g\in G_c$.

\begin{lemma}\label{lem:R}
If some dominating set of $k$ queens has case $c$, then $\Phi(c)\wedge\mathrm{SBP}(c)$ is satisfiable.
\end{lemma}
\begin{proof}
If $D$ has case $c$ and $g\in G_c$, then $g(D)$ is a dominating $k$-set with case $g(c)=c$. Choose
$g\in G_c$ with $v(g(D))$ lexicographically least and put $D'=g(D)$. For $h\in G_c$,
$\pi_h(v(D'))=v(hg(D))\ge v(D')$ because $hg\in G_c$. By Lemma~\ref{lem:sound} applied to $D'$, with the
chain variables of the lex-leader constraints set accordingly, the formula is satisfied.
\end{proof}

So Proposition~\ref{prop:cover} remains valid if $\Phi(c)\wedge\mathrm{SBP}(c)$ is used in place of
$\Phi(c)$ for any subset of the cases. For a case with box $[a,b]\times[c,d]$, \emph{layer} $j$ consists of
the four occupancy variables of the rows $c+j$, $d-j$ and the columns $a+j$, $b-j$. The $16$ assignments
of a layer are exhaustive, so a formula is unsatisfiable if it is unsatisfiable under each of them. Our
driver solves a hard case with $\mathrm{SBP}$ as a whole and replaces a \emph{cube} (a partial assignment
of layers $1,\dots,j$) that exceeds the time limit by its $16$ extensions to layer $j+1$; a separate check
verifies from the records alone that the refuted cubes of each case form such a cover.

\section{The computation for \texorpdfstring{$n=35$}{n=35}}\label{sec:n35}

\paragraph{Upper bound.} The $18$-queen dominating set of $Q_{34}$ of Section~\ref{sec:even} together with
the corner $(34,34)$ is a $19$-queen dominating set of $Q_{35}$:
$(1,19)$, $(3,7)$, $(5,27)$, $(7,9)$, $(9,17)$, $(11,1)$, $(13,23)$, $(15,15)$, $(17,31)$, $(19,5)$,
$(21,13)$, $(23,21)$, $(25,3)$, $(27,33)$, $(29,11)$, $(31,25)$, $(32,32)$, $(33,29)$, $(34,34)$, as
(column, row). It is not independent. The $19$-set of \"Osterg\aa rd and Weakley~\cite[\S5]{OW} is: in
centred coordinates $-17,\dots,17$, the squares $(x,y)$ with $x=-17,-15,\dots,17$ and
$y=3,-17,-9,13,7,-11,1,9,-7,11,-13,-5,15,-15,-1,5,17,-3$, together with $(2,2)$. Our verification script
checks that both dominate $Q_{35}$ and that the second is independent, so $i(Q_{35})\le19$.

\paragraph{Lower bound.} The list $\mathcal L(35,18)$ has $\clframesXXXV$ canonical frames and
$\clcasesXXXV$ cases. Every formula $\Phi(c)$ was written as a DIMACS file, its SHA-256 hash recorded,
and CaDiCaL~\clcadicalVersion~\cite{CaDiCaL} (default options) run on it with a DRAT proof, which
\texttt{drat-trim} checked in backward mode; the proofs were deleted after checking. The run had three
phases (Table~\ref{tab:35}). The non-square boxes were run first, then the square boxes with a positive
deficit, each case with a time limit of $900$\,s. The remaining $\clphaseThreeCasesXXXV$ cases, all with
deficit vector $0$ (so that the $18$ queens would be pairwise non-attacking), are the square boxes and
those with $|w-h|=1$ and small margins; they were run with residual symmetry breaking
(Lemma~\ref{lem:R}) and adaptive cube splitting with a limit of $1800$\,s per cube. Of these,
$\clrefUnsplitXXXV$ were refuted as a whole and $\clrefSplitXXXV$ by covers of cubes, $76$ of them by the
$16$ cubes of layer~$1$ and \clsecondLayerXXXV{} with a second layer, using $\clcubesXXXV$ refuted cubes in
all. The records also contain $\cltimeoutRecXXXV$ time-outs: seven cases that timed out in an earlier pass
with a $300$\,s limit and were then run in phase~3, and one cube that was replaced by its $16$ children.

\begin{table}[ht]\centering\small
\begin{tabular}{lrrr}\toprule
phase & cases & CaDiCaL (CPU h) & \texttt{drat-trim} (CPU h)\\\midrule
1: non-square boxes & \clphaseOneCasesXXXV & \clphaseOneSolveXXXV & \clphaseOneCheckXXXV\\
2: square boxes, positive deficit & \clphaseTwoCasesXXXV & \clphaseTwoSolveXXXV & \clphaseTwoCheckXXXV\\
3: deficit $0$, $|w-h|\le1$ (SBP, cubes) & \clphaseThreeCasesXXXV & \clphaseThreeSolveXXXV & \clphaseThreeCheckXXXV\\\midrule
total & \clcasesXXXV & \clhSolveXXXV & \clhCheckXXXV\\
\bottomrule\end{tabular}
\caption{The computation for $n=35$, $k=18$: every case refuted, every DRAT proof verified. Single-core CPU
hours on a shared machine, up to eight processes.}\label{tab:35}
\end{table}

Every case of $\mathcal L(35,18)$ is refuted, by a plain record or by a complete cover of cubes, all
UNSAT with verified proofs; there is no satisfiable case. The proofs totalled about $\clproofGBXXXV$\,GB, the
largest $\clmaxProofGBXXXV$\,GB. The slowest plain case took $\clmaxPlainXXXV$\,s to solve, and the slowest case
in all, solving and checking all its cubes, $\clmaxCaseXXXV$\,s. At the end of the run every one of the
$\clrehashAllXXXV$ refuting formulas was rebuilt from the case by the encoder and its hash compared with the
recorded one; the verification script repeats this for a seeded sample of $\clrehashSample$ formulas by
default and for all of them on request, re-solves a sample of cases with proofs, and checks that the set
of cases in the records equals $\mathcal L(35,18)$, rebuilt from first principles.

\paragraph{What the proof rests on.} Theorem~\ref{thm:main} follows from Proposition~\ref{prop:cover},
Lemmas~\ref{lem:sound} and~\ref{lem:R}, the cover argument for cubes, and the explicit sets above. Its
correctness depends on the proofs of Section~\ref{sec:frame}; on the enumeration of $\mathcal L(n,k)$
(about $60$ lines of Python, \texttt{code/frame/geom.py}); on the encoder (\texttt{code/frame/enc.py}, about
$190$ lines including the sequential counter) and the lex-leader clauses
(\texttt{sbp\_clauses} in \texttt{code/frame/hard\_test.py}); on the coverage check; and on
\texttt{drat-trim}. It does not depend on CaDiCaL, on any colour argument or on any structure theorem
from the literature. The reduction (Section~\ref{sec:frame}) and the completeness of the list are
formalised in Lean (Section~\ref{sec:lean}); the encoder and the SAT certificates are not.

\section{Even boards}\label{sec:even}

We ran the same code, with DRAT proofs, for $k=n/2$ and $n=26,28,32,34,36,40,42,44,46$, and for
$(n,k)=(35,17)$ (Table~\ref{tab:even}). Every case is unsatisfiable and every proof was verified; no case
timed out at the limit of $1800$\,s, so no case needed symmetry breaking or cubes, and the result for these
boards rests only on Proposition~\ref{prop:cover} and Lemma~\ref{lem:sound}. The encoder and the
enumeration are the files of the $n=35$ run, unchanged. Together with explicit sets of $n/2+1$ queens this
proves Theorems~\ref{thm:even} and~\ref{thm:new}. The case $(35,17)$ reproduces the known bound
$\gamma(Q_{35})\ge18$. The numbers of canonical frames for $n=26,28,32,34,36$ equal the numbers of boxes
reported in~\cite[Table~1]{HC}. For $n=40,\dots,46$ the case list was also rebuilt by a separate
enumeration that maps boxes geometrically and checks the number of frames by Burnside's lemma; the lists
agree. As for $n=35$, the verification script rebuilds each list, checks that every case has exactly one
refuting record, rebuilds the formulas of a sample of records and compares their hashes.

\begin{table}[ht]\centering\small
\begin{tabular}{rrrrrrrr}\toprule
$n$ & $k$ & frames & cases & CaDiCaL (s) & \texttt{drat-trim} (s) & proofs (GB) & slowest case (s)\\\midrule
\clrowFa
\clrowFb
\clrowFc
\clrowFd
\clrowFe
\clrowFg
\clrowFh
\clrowFi
\clrowFj
\clrowFf
\bottomrule\end{tabular}
\caption{The frame method on further boards: every case UNSAT with a verified DRAT proof. Single-core
CPU seconds on a shared machine, four to six processes; the times depend on the load (the run for $n=46$
had the machine almost to itself).}\label{tab:even}
\end{table}

The upper bounds come from sets found by a SAT search for a permutation-like placement on the odd lines
plus one queen near a corner, checked directly, as (column, row):
\begin{itemize}
\item $Q_{32}$, $17$ queens: $(1,23)$, $(3,11)$, $(5,17)$, $(7,27)$, $(9,1)$, $(11,7)$, $(13,15)$, $(15,31)$,
$(17,21)$, $(19,25)$, $(21,9)$, $(23,3)$, $(25,19)$, $(27,5)$, $(29,13)$, $(30,30)$, $(31,29)$;
\item $Q_{34}$, $18$ queens: $(1,19)$, $(3,7)$, $(5,27)$, $(7,9)$, $(9,17)$, $(11,1)$, $(13,23)$, $(15,15)$,
$(17,31)$, $(19,5)$, $(21,13)$, $(23,21)$, $(25,3)$, $(27,33)$, $(29,11)$, $(31,25)$, $(32,32)$, $(33,29)$;
\item $Q_{36}$, $19$ queens: $(1,27)$, $(3,13)$, $(5,9)$, $(7,25)$, $(9,3)$, $(11,19)$, $(13,35)$, $(15,5)$,
$(17,31)$, $(19,15)$, $(21,23)$, $(23,1)$, $(25,11)$, $(27,33)$, $(29,21)$, $(31,29)$, $(33,7)$, $(34,34)$, $(35,17)$;
\item $Q_{40}$, $21$ queens: $(1,17)$, $(3,27)$, $(5,33)$, $(7,9)$, $(9,5)$, $(11,23)$, $(13,19)$, $(15,25)$,
$(17,37)$, $(19,3)$, $(21,15)$, $(23,11)$, $(25,1)$, $(27,31)$, $(29,21)$, $(31,39)$, $(33,13)$, $(35,7)$, $(37,35)$,
$(38,38)$, $(39,29)$;
\item $Q_{42}$, $22$ queens: $(1,23)$, $(3,29)$, $(5,11)$, $(7,21)$, $(9,39)$, $(11,1)$, $(13,7)$, $(15,19)$,
$(17,25)$, $(19,37)$, $(21,17)$, $(23,5)$, $(25,35)$, $(27,13)$, $(29,27)$, $(31,33)$, $(33,3)$, $(35,9)$, $(37,15)$,
$(39,31)$, $(40,40)$, $(41,41)$;
\item $Q_{46}$, $24$ queens: $(0,0)$, $(1,11)$, $(3,25)$, $(5,19)$, $(7,35)$, $(9,39)$, $(11,9)$, $(13,31)$,
$(15,1)$, $(17,43)$, $(19,21)$, $(21,17)$, $(23,41)$, $(25,29)$, $(27,5)$, $(29,23)$, $(31,37)$, $(33,3)$, $(35,45)$,
$(37,13)$, $(39,7)$, $(41,15)$, $(43,33)$, $(45,27)$.
\end{itemize}
For $Q_{44}$ we take Neuhaus's $22$-queen dominating set of $Q_{43}$ (a ``0-1-cover'', \cite[App.~B]{Neuhaus};
a file of Neuhaus's solutions repository~\cite{NeuhausSol}, licensed CC~BY~4.0 and included unchanged
in our repository) and add the corner $(43,43)$, which covers the new row and column; the
script checks both sets directly. For $n=26,28$ the sets of Section~\ref{sec:relax} are used. Upper
bounds $\gamma(Q_n)\le n/2+1$ for these $n$ are also in~\cite{OW,Weakley2022}.

\section{Validation of the frame method}\label{sec:fvalid}

The certificates make the result independent of the solver, but not of the case list, the encoder or the
proofs of Section~\ref{sec:frame}. These were tested as follows; the verification script reruns or
rechecks each item.
\begin{itemize}
\item \emph{Identities.} Theorems~\ref{thm:identities}(F), (V), (H), in the general form with the term
$U_X$, and the facts (E3)--(E5) were checked by direct counting on every set of at most $n$ squares
with a frame for $n\le5$ and on random and random dominating sets up to $n=16$: $82\,466$ sets, $29\,203$ of
them with $w=1$ or $h=1$. On random sets, the number of true waste literals of the encoder equals the
corresponding left-hand side.
\item \emph{Exact solution sets.} For nine pairs $(n,k)$ up to $(10,5)$, including $k>n/2$ and odd $n$, all
models of all case formulas, closed under the symmetries, are exactly the dominating $k$-sets found by a
plain enumeration with no frames and no identities. This tests the case list, the symmetry action,
Proposition~\ref{prop:cover} and the encoder together.
\item \emph{Known values.} For $k=n/2$ and every even $n\le30$ the formulas of all cases are
satisfiable for some case exactly when $n\in\{4,6,10,12,18,30\}$, that is, when $\gamma(Q_n)=n/2$. For
$k=(n-1)/2$ and every odd $n\le31$ they are satisfiable exactly for $n=3,11$. For $k=(n+1)/2$ they are
satisfiable for $n=5,7,9,13,17,19,21$ and unsatisfiable for $n=15$, where $\gamma(Q_{15})=9$; the runs for
$n=5,7,9,13,15$ are complete. Every model is checked to be a dominating set with the case it was found
for. The only negative control among odd boards with $k=(n+1)/2$ is therefore $n=15$.
\item \emph{Residual symmetry breaking.} For all $3\,566$ cases with a non-trivial stabiliser for the
eight pairs $(n,k)$ from $(4,2)$ to $(10,5)$, the models of $\Phi\wedge\mathrm{SBP}$, closed under the
stabiliser, are exactly the models of $\Phi$.
\item \emph{Second encoding.} For $n=32$, a second encoding written separately (totalizers, ladder
at-most-one constraints, identities as equalities; \texttt{code/frame/enc\_b.py}) solved with Glucose~4,
and the first encoding solved with CaDiCaL~1.9.5, give UNSAT on all $11\,466$ cases.
\item \emph{Planted positives.} Thirty-five known dominating sets, among them Kamenetsky's best known sets
for $n\le26$, sets of $Q_{27}$, \dots, $Q_{31}$, two $17$-sets of $Q_{32}$ and our sets of $Q_{34}$ and
$Q_{36}$ (at $k=n/2+1$), are accepted by the formula of their case in every orientation with a canonical frame, and a
non-dominating variant of each is rejected (recorded; not rerun by the script).
\end{itemize}

\section{An independent cross-check for \texorpdfstring{$n=35$}{n=35}}\label{sec:xcheck}

Because the negative controls for odd boards are few, the $n=35$ result was cross-checked with a second
pipeline, written without reading the first encoder; it shares only the definitions of
Section~\ref{sec:frame}.
\begin{itemize}
\item \emph{Case list.} A separate enumeration of frames and admissible cases computes the action of the
symmetries on cases geometrically rather than from a table. For $(35,18)$ it gives the same
$\clcasesXXXV$ cases.
\item \emph{Encoding X.} Cardinalities by odd-even merge sorting networks restricted to the needed
outputs~\cite{Batcher}, at-most-one constraints by the product encoding, ``exactly $k$ queens'' always,
neediness by explicit conjunction variables, and all auxiliary variables fully defined. The identities
are imposed as equalities in a form derived by a second double count: for a set $X$ of border squares and
$\mathrm{cap}\in\{1,2\}$,
$\sum_L o(L)\,(\mathrm{cap}-\nu_X(L))+\#\{q\in X\text{ needy}:m(q)=2\}=\mathrm{cap}(2k-\dT-\dS)-N_X$, where
$\nu_X(L)$ counts needy squares of $X$ on $L$ and $N_X$ is fixed by the case. Diagonals that meet $X$ more
than $\mathrm{cap}$ times are encoded exactly, so this form needs neither (E4) nor (E5), and (V) and (H)
are imposed for every box shape.
\item \emph{Solver.} Kissat~4.0.4~\cite{Kissat}, default options, without proofs, and \emph{no symmetry
breaking at all}. A formula that exceeds $4000$\,s is split into $16$ cubes on the occupancy of four
diagonals (those through the corners of the box first), recursively; a separate script checks from the
records that every tree is complete.
\end{itemize}

\paragraph{Controls.} Encoding X reproduces the exact solution sets of a plain enumeration for ten pairs
$(n,k)$ up to $(11,5)$, and accepts $32$ known dominating sets in every orientation with a canonical frame
(recorded). In complete runs it refutes every case for $k=(n-1)/2$ and every odd $n=5,\dots,\clxKmMaxN$
except for one satisfiable case at $n=11$ (the known $5$-set), all $\clxKmCasesXXXV$ cases of $(35,17)$
included; for $(13,7)$ it finds exactly the $\clxAllThirteenSat$ satisfiable cases of the main pipeline
among $\clxAllThirteenCases$; and for $(15,8)$ it refutes all $\clxAllFifteen$ cases. On the zero-deficit
cases of $(13,7)$, $(15,8)$, $(17,9)$ and $(19,10)$ (the type of the hardest $n=35$ cases), the main
encoder with CaDiCaL~1.9.5 and encoding X with Kissat give the same verdict on every case.

\paragraph{The hard cases and a sample.} The cross-check was run on all $\clxHardCases$ cases of phase~3,
which the main computation refuted only with symmetry breaking or cubes, and on a stratified sample of
$\clxSampleCases$ of the other cases ($2000$ uniformly random and the $200$ slowest in the main run).
Every one of the $\clxHardCases$ hard cases is unsatisfiable under encoding X: $\clxHardSplit$ of them
needed cube splitting, and their trees have $\clxHardLeaves$ unsatisfiable leaves in all; the formulas took
$\clxHardCpuH$ CPU hours. All $\clxSampleCases$ sampled cases are unsatisfiable without splitting
($\clxSampleCpu$ CPU seconds). There is no satisfiable formula and no disagreement with the main
computation. The verification script checks from the records that every tree is complete, and rebuilds
all $\clxHardRehash$ formulas of the hard trees and all $\clxSampleCases$ of the sample and compares their
hashes. Kissat produced no proofs here: the cross-check is independent evidence for the encoding and the
case list, while the certificates of Section~\ref{sec:n35} remain the proof.

\section{Formalisation in Lean}\label{sec:lean}

The reduction of Section~\ref{sec:frame} is formalised in Lean~4~\cite{Lean4} with Mathlib~\cite{Mathlib}
(directory \texttt{lean/}, Lean and Mathlib v4.35.0). Squares are elements of
$\mathrm{Fin}\,n\times\mathrm{Fin}\,n$, domination is defined by attacks along lines and shown to be
domination in the queen's graph (a \texttt{SimpleGraph}), and $\gamma(Q_n)$ is the least size of a
dominating set.
\begin{itemize}
\item Lemma~\ref{lem:facts}, Theorem~\ref{thm:identities} (as exact identities in $\mathbb Z$, for all
$n$ and all sets with a frame, dominating or not), the consequences for $k=n/2$ and for odd $n$, the
action of the symmetries on frames and deficits, Proposition~\ref{prop:cover}, the semantic part of
Lemma~\ref{lem:sound} and Lemma~\ref{lem:R} are proved for general $n$ and $k\le n-2$. The semantic
content of $\Phi(c)$ is a structure \texttt{CaseSat n k c D} with one field per clause group.
\item The enumeration of $\mathcal L(n,k)$ is a Lean function, proved to list exactly the admissible
cases with canonical frame. For $(32,16)$ and $(35,18)$ it is shown, by $\clleanPieces$ kernel
computations (\texttt{decide +kernel}, one per pair of horizontal margins), to equal the explicit
lists of $11\,466$ and $\clcasesXXXV$ cases of the runs.
\item The $19$-queen set dominates $Q_{35}$ and the $17$-queen set dominates $Q_{32}$.
\end{itemize}
The final theorem for $n=35$, \texttt{gamma\_35\_eq\_19\_of\_cases35\_unsat\_mixed}, states
\begin{multline*}
  \Bigl(\forall c\in\texttt{cases35}:\ \neg\exists D\ \texttt{CaseSat}\ 35\ 18\ c\ D\ \ \vee\
  \neg\exists D\ \bigl(\texttt{CaseSat}\ 35\ 18\ c\ D\wedge\texttt{SymBreak}\ c\ D\bigr)\Bigr)\\
  \Longrightarrow\ \texttt{gamma}\ 35=19,
\end{multline*}
where \texttt{cases35} is the list of the run and \texttt{SymBreak} the lex-leader condition; the
analogous theorem for $n=32$ has the hypothesis without \texttt{SymBreak}. All $\clleanTheorems$ theorems
of the axiom report, and all kernel computations, depend only on \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}; there is no \texttt{sorry} and no
\texttt{native\_decide}. The general theorems (\texttt{main\_even}, \texttt{lt\_gamma\_of\_cases\_unsat})
apply to every even $n$, but the explicit case lists of $n=26,28,34,36,40,\dots,46$ are not in Lean; for
those boards the identification of the run with $\mathcal L(n,k)$ rests on the Python enumeration, checked
for $n=40,\dots,46$ by the separate enumeration of Section~\ref{sec:even}.

\paragraph{What is not formalised.} The hypothesis \texttt{H} is what the computation establishes, by
steps outside Lean: (i) that a set $D$ with \texttt{CaseSat n k c D} yields a model of the CNF written by
the encoder, i.e.\ the syntactic part of Lemma~\ref{lem:sound} (definitional variables, waste variables,
sequential counters, at-most-one clauses), and the same for the lex-leader clauses and the exhaustiveness
of cubes; (ii) that each CNF is unsatisfiable, which rests on the DRAT proofs and \texttt{drat-trim}, and
the identification of each record with its formula by the CNF hash; (iii) that the Lean data file equals
the set of refuted cases in the records, which a script checks (it also checks the list against the
Python enumeration).

\section{A second proof for \texorpdfstring{$n=26$ and $n=28$}{n = 26 and n = 28}: a line relaxation}\label{sec:relax}

This section gives a proof of $\gamma(Q_{26})>13$ and $\gamma(Q_{28})>14$ that is independent of the box
method in its reduction and in its code. It keeps all the chosen empty rows and columns rather than only
the outermost ones, forgets where the queens are, and records only which diagonals of each colour must
be occupied to cover the grid of empty rows and columns. The notation of this section is separate from
that of Sections~\ref{sec:frame}--\ref{sec:lean}.

\subsection{The relaxation}

Index rows and columns by $[0,n)=\{0,\dots,n-1\}$ and write $(r,x)$ for the square in row $r$ and
column $x$. Its \emph{colour} is $r+x\bmod 2$. Its \emph{difference line} is $r-x$ and its \emph{sum
line} is $r+x$. Since $r-x\equiv r+x\pmod 2$, all squares of a line have the same colour, which we call
the colour of the line. A queen on $(r,x)$ lies on exactly one difference line and one sum line, both of
its own colour, and attacks diagonally only squares of its own colour.

Let $D$ be a dominating set of $Q_n$ with $|D|=g$, and let $z_0,z_1$ be the numbers of queens of
colour $0$ and $1$. Put $s=n-g$. Since $D$ meets at most $g$ rows and at most $g$ columns, at least $s$
rows and at least $s$ columns contain no queen.

\begin{definition}
For $A,B\subseteq[0,n)$ and $q\in\{0,1\}$ let $H_q(A,B)$ be the bipartite graph whose two vertex classes
are the difference lines and the sum lines of colour $q$. Its edges are the squares $(r,x)\in A\times B$
of colour $q$, the square $(r,x)$ joining the lines $r-x$ and $r+x$. For $z=(z_0,z_1)$ call $(A,B)$
\emph{$z$-feasible} if, for $q=0,1$, $H_q(A,B)$ has a vertex cover consisting of at most $z_q$
difference lines and at most $z_q$ sum lines.
\end{definition}

\begin{lemma}\label{lem:relax}
If $A$ is a set of empty rows and $B$ a set of empty columns of $D$, then $(A,B)$ is $(z_0,z_1)$-feasible.
\end{lemma}
\begin{proof}
A square $(r,x)\in A\times B$ is unoccupied, and no queen shares its row or its column. Hence it is
attacked along a diagonal, by a queen which then has the colour of $(r,x)$. So the difference and sum
lines of colour $q$ that carry a queen cover all edges of $H_q(A,B)$. There are at most $z_q$ of each
kind, since each queen of colour $q$ lies on one line of each kind and queens of colour $1-q$ lie on no
line of colour $q$.
\end{proof}

Feasibility is monotone: if $A'\subseteq A$ and $B'\subseteq B$, then $H_q(A',B')$ is a subgraph of
$H_q(A,B)$, so every sub-pair of a feasible pair is feasible. A search that builds $A$ and $B$ element by
element may therefore stop as soon as the partial pair is infeasible. Two certificates of
infeasibility are used.
\begin{enumerate}
\item[(M)] \emph{Matching bound.} A vertex cover of $H_q$ has at least $\nu(H_q)$ vertices, where $\nu$
is the matching number. So $\nu(H_q(A,B))>2z_q$ implies infeasibility. A matching of $H_q(A,B)$ is a set
of colour-$q$ squares of $A\times B$, no two on a common diagonal.
\item[(K)] \emph{Forced lines.} Distinct squares on one line lie on distinct lines of the other kind.
So a line containing more than $z_q$ squares of the graph belongs to every admissible cover, as
otherwise more than $z_q$ lines of the other kind would be needed. Removing forced lines, lowering the
budgets and iterating, and then applying (M) to the remaining graph against the remaining total budget,
gives a valid test.
\end{enumerate}

\begin{lemma}[symmetry]\label{lem:sym}
Let $n$ be even and $\bar X=\{n-1-i:i\in X\}$.
\begin{enumerate}
\item The transpose $(r,x)\mapsto(x,r)$, the half-turn $(r,x)\mapsto(n-1-r,n-1-x)$ and the anti-transpose
$(r,x)\mapsto(n-1-x,n-1-r)$ preserve colours. With the identity they form a group $K$ of order $4$. They
map a dominating set with empty rows $A$ and empty columns $B$ to a dominating set with the same colour
sizes and with empty rows and columns $(B,A)$, $(\bar A,\bar B)$ and $(\bar B,\bar A)$ respectively.
\item $z$-feasibility of $(A,B)$ is invariant under this action of $K$.
\item The reflection $(r,x)\mapsto(r,n-1-x)$ exchanges the two colours.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The colour of the image square is $x+r$, $2n-2-(r+x)$ and $2n-2-(r+x)$ respectively, all
$\equiv r+x$. The statement about empty lines is immediate. (2) The three maps send difference lines to
difference lines ($r-x\mapsto x-r$, $x-r$, $r-x$) and sum lines to sum lines ($r+x\mapsto r+x$,
$2n-2-(r+x)$, $2n-2-(r+x)$), preserving colours. Hence they induce isomorphisms $H_q(A,B)\cong
H_q(\sigma(A,B))$ which respect the two vertex classes, and admissible covers correspond. (3) The image
of $(r,x)$ has colour $r+n-1-x\equiv r+x+1$ because $n$ is even.
\end{proof}

\begin{proposition}\label{prop:complete}
Let $n$ be even and $g<n$. Let $\mathcal L$ be a set of pairs $(A,B,z_0)$, with $|A|=|B|=s$ and
$z_0\le\lfloor g/2\rfloor$, such that
\begin{enumerate}
\item[(a)] for every $z_0\le\lfloor g/2\rfloor$, every $(z_0,g-z_0)$-feasible pair of $s$-sets lies in
the $K$-orbit of a pair $(A,B)$ with $(A,B,z_0)\in\mathcal L$, and
\item[(b)] for every $(A,B,z_0)\in\mathcal L$, no set of $g$ queens contained in
$([0,n)\setminus A)\times([0,n)\setminus B)$ with at most $z_0$ queens of colour $0$ and at most
$g-z_0$ of colour $1$ dominates $Q_n$.
\end{enumerate}
Then $\gamma(Q_n)>g$.
\end{proposition}
\begin{proof}
Suppose $D$ is a dominating $g$-set. After the reflection of Lemma~\ref{lem:sym}(3) if needed,
$z_0(D)\le z_1(D)$, so $z_0(D)\le\lfloor g/2\rfloor$. Choose $s$-sets $A_0$, $B_0$ of empty rows and
columns. By Lemma~\ref{lem:relax}, $(A_0,B_0)$ is $(z_0(D),z_1(D))$-feasible, so by (a) there are
$\sigma\in K$ and $(A,B,z_0(D))\in\mathcal L$ with $\sigma(A_0,B_0)=(A,B)$. By Lemma~\ref{lem:sym}(1),
$\sigma D$ is a dominating $g$-set with the same colour sizes whose queens avoid the rows $A$ and the
columns $B$, contradicting~(b).
\end{proof}

\subsection{The computation}\label{sec:comp}

\paragraph{Stage 1 (pairs).} A depth-first search decides membership of rows and columns in $A$ and $B$
in the order row~$0$, column~$0$, row~$n{-}1$, column~$n{-}1$, row~$1$, column~$1$, \dots, from the
outside in. It maintains a maximum matching of $H_0\cup H_1$ incrementally, prunes with (M) and~(K),
and after every block of four decisions (rows and columns $t$ and $n-1-t$) discards prefixes that
cannot extend to the canonical member of their $K$-orbit. The canonical member is the one whose
sequence of block codes is lexicographically least, and the block code of an image depends only on the
same block of the original, so this test is exact. At the leaves it decides the constrained vertex
cover problem exactly, by branching. The output is a list of canonical feasible pairs. The search is
split into parts by the index of the search node at depth~$16$ modulo the number of parts. For $n=26$
there are $480$ parts per colour split; for $n=28$ there are $480$ parts for each $z_0\le4$ and $4\,800$
for each $z_0\ge5$.

\paragraph{Stage 2 (queens).} For each pair a branch-and-bound search finds all $g$-sets of queens
inside the allowed region, with the prescribed colour sizes, that dominate the whole board. It picks an
undominated square with the fewest available attackers and branches over those attackers, forbidding
earlier siblings so that the branches partition the search space. It prunes with greedy packings of
undominated squares whose sets of available attackers are pairwise disjoint, both overall and per colour.

\paragraph{The case $n=26$.} Here $g=s=13$ and $z_0\in\{0,\dots,6\}$. Table~\ref{tab:26} lists the work.
Stage~1 leaves canonical feasible pairs only for the split $(6,7)$, where there are $\clpairsSix$ of
them, and for the monochromatic split $(0,13)$. In the latter case there is exactly one pair: $A$ is the
set of odd rows and $B$ the set of even columns. This agrees with Weakley's structure
theory~\cite{Weakley2022}, which the computation does not use. Stage~2 finds no dominating set for any
of the $\clpairsTotal$ pairs. The SHA-256 hash of the survivor list begins with \texttt{\clsurvSha}.
In total stage~1 took $\clhStageOne$ and stage~2 $\clhStageTwo$ CPU hours (single cores of a shared
machine).

\begin{table}[ht]\centering\small
\begin{tabular}{lrrrrrrrr}\toprule
& \multicolumn{3}{c}{stage 1} & \multicolumn{3}{c}{stage 2} & \multicolumn{2}{c}{certificate}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-7}\cmidrule(lr){8-9}
$(z_0,z_1)$ & nodes & pairs & CPU s & nodes & CPU s & sets & cubes & CPU s\\\midrule
\clrowZa
\clrowZb
\clrowZc
\clrowZd
\clrowZe
\clrowZf
\clrowZg
\bottomrule\end{tabular}
\caption{The computation for $n=26$, $g=13$. Stage~1 and stage~2 are the search programs of
Section~\ref{sec:comp}. The last two columns refer to the stage-1 certificate of
Section~\ref{sec:cert}: the number of solved cubes and the CPU time of CaDiCaL plus \texttt{drat-trim}.
Single-core CPU seconds on a shared machine.}\label{tab:26}
\end{table}

\paragraph{The case $n=28$.} Here $g=s=14$ and $z_0\in\{0,\dots,7\}$. Table~\ref{tab:28} lists the work
for the $\clpartsXXVIII$ parts. Stage~1 leaves canonical feasible pairs only for the splits $(7,7)$
($\clpairsSevenXXVIII$ pairs) and $(6,8)$ ($\clpairsSixXXVIII$ pairs), and for $(0,14)$ and $(1,13)$. In the
last two cases there is again exactly one pair, $A$ the odd rows and $B$ the even columns, whose grid
$A\times B$ consists of squares of a single colour. This again agrees with Weakley's results: by
Theorem~17 and Proposition~11 of~\cite{Weakley2022} a $14$-dominating set of $Q_{28}$ would have colour
classes $\{7,7\}$ or $\{6,8\}$. Altogether there are $\clpairsTotalXXVIII$ pairs; the SHA-256 hash of the
survivor list begins with \texttt{\clsurvShaXXVIII}. Stage~1 took $\clhStageOneXXVIII$ CPU hours. Of the
parts, $\clcloudPartsXXVIII$ (all but $16$ of those with $z_0=7$, and $2673$ of those with $z_0=6$) were run on
rented single-core cloud containers (Modal), compiled there from the same source inside a pinned
Debian image. The cost was about US\$4. Every returned part was checked locally against its log and its
SHA-256 hash before it was accepted, and the remaining parts, including $16$ that exceeded the time limit
of the cloud calls, ran locally. The cloud cores were about $1.8$ times slower than the local ones, which
inflates the CPU times of Table~\ref{tab:28}.

For $n=28$ condition~(b) of Proposition~\ref{prop:complete} rests on the SAT check of
Section~\ref{sec:cert} alone. The branch-and-bound search of stage~2 was run only on the
$\clplacePairsXXVIII$ pairs with $z_0\in\{1,6\}$, in $\clplaceCpuXXVIII$\,s; it found no dominating set.
Its running time has a heavy tail (up to $10^3$\,s for a single pair with $z_0=6$), so we did not run it
on the $\clpairsSevenXXVIII$ pairs with $z_0=7$. On the pair with $z_0=0$ we stopped it after $3.6$ hours.

\begin{table}[ht]\centering\small
\begin{tabular}{lrrrrrr}\toprule
& \multicolumn{3}{c}{stage 1} & \multicolumn{2}{c}{certificate} & \multicolumn{1}{c}{SAT stage 2}\\
\cmidrule(lr){2-4}\cmidrule(lr){5-6}\cmidrule(lr){7-7}
$(z_0,z_1)$ & nodes & pairs & CPU s & cubes & CPU s & CPU s\\\midrule
\clrowYa
\clrowYb
\clrowYc
\clrowYd
\clrowYe
\clrowYf
\clrowYg
\clrowYh
\bottomrule\end{tabular}
\caption{The computation for $n=28$, $g=14$. Stage~1 is the search program of Section~\ref{sec:comp};
most of the stage-1 time for $(7,7)$ and part of it for $(6,8)$ was spent on slower cloud cores. The
certificate columns refer to the stage-1 certificate of Section~\ref{sec:cert}, and the last column to
the SAT check of condition~(b), each CaDiCaL plus \texttt{drat-trim}. Single-core CPU seconds.}\label{tab:28}
\end{table}

\subsection{Certificates}\label{sec:cert}

The two searches of Section~\ref{sec:comp} are fast but intricate programs. Both conditions of
Proposition~\ref{prop:complete} were therefore also established by SAT solving with proofs: CaDiCaL
\clcadicalVersion~\cite{CaDiCaL} writes a DRAT proof of unsatisfiability for each formula and
\texttt{drat-trim}~\cite{DRATtrim} checks it. The formulas are produced by two short encoders that do not
share code with the search programs. Cardinality constraints use the sequential counter~\cite{Sinz}.

\paragraph{Condition (b).} For each listed pair, the formula has one variable per allowed square, one
clause per square of the board stating that some allowed square attacking it (or equal to it) carries a
queen, and constraints that at most $z_q$ queens have colour~$q$. For $n=26$ all $\clpairsTotal$
formulas are unsatisfiable, and all $\clpairsTotal$ proofs were verified. CaDiCaL took $\clsatSolve$\,s
in total and \texttt{drat-trim} $\clsatCheck$\,s. The monochromatic pair is by far the hardest instance
($\clsatMonoSolve$\,s and $\clsatMonoCheck$\,s); each other instance takes less than $\clsatOtherMax$\,s for
each of the two steps. For $n=28$ all $\clpairsTotalXXVIII$ formulas are unsatisfiable and all proofs were
verified, in $\clsatSolveXXVIII$\,s (CaDiCaL) and $\clsatCheckXXVIII$\,s (\texttt{drat-trim}). The hardest
instance is again the pair whose grid has a single colour, here with $z_0=0$ ($\clsatMonoSolveXXVIII$\,s and
$\clsatMonoCheckXXVIII$\,s); every other instance takes less than $\clsatOtherMaxXXVIII$\,s for each step.

\paragraph{Condition (a).} Fix $z_0$. The formula $F_{z_0}$ has variables $a_r$ (row $r$ is in $A$), $b_x$
(column $x$ is in $B$), $y_d$ (difference line $d$ in the cover) and $w_t$ (sum line $t$ in the cover), with the
constraints $|A|=|B|=s$, at most $z_q$ chosen difference lines and at most $z_q$ chosen sum lines of
colour~$q$, and, for every square, the clause $\neg a_r\vee\neg b_x\vee y_{r-x}\vee w_{r+x}$. The
projections of its models to the variables $a,b$ are exactly the $z$-feasible pairs. For each listed
pair $(A,B,z_0)$ and each of its four images $(P,Q)$ under $K$ we add the clause
$\bigvee_{r\in P}\neg a_r\vee\bigvee_{x\in Q}\neg b_x$, which excludes $(P,Q)$. Condition~(a) for this
$z_0$ says exactly that the resulting formula $F'_{z_0}$ is unsatisfiable.

We refute $F'_{z_0}$ by cube and conquer~\cite{CubeConquer}, with a symmetry reduction. Fix the $4T$
variables $a_t,a_{n-1-t},b_t,b_{n-1-t}$ ($t<T$) in all $16^T$ ways; these cubes cover all assignments.
The group $K$ acts on the cubes, and $F'_{z_0}\wedge c$ is satisfiable if and only if
$F'_{z_0}\wedge\sigma c$ is: the projections of the models of $F'_{z_0}$ form a $K$-invariant set of
pairs, by Lemma~\ref{lem:sym}(2) and because the excluded set is a union of orbits. So it suffices to
refute $F'_{z_0}\wedge c$ for one cube $c$ in each orbit. We used $T=2$ ($\clcubesSmall$ orbits) for
$z_0\le5$ and $T=3$ ($\clcubesSix$ orbits) for $z_0=6$ and, for $n=28$, $z_0=7$. A short script checks
that the orbits of the chosen cubes cover all $16^T$ cubes. Every cube formula was refuted and every
proof verified. For $n=26$ this took $\clhCert$ CPU hours and the proofs were about $\clcertProofGB$\,GB in
all. For $n=28$ it took $\clhCertXXVIII$ CPU hours; for $z_0=7$ the formula has $\clclausesSevenXXVIII$
clauses, most of them exclusion clauses, the largest proof was $\clcertMaxProofGBXXVIII$\,GB and all proofs
together about $\clcertProofGBXXVIII$\,GB. The proofs were deleted after checking. The encoder rebuilds the
formulas deterministically, their SHA-256 hashes are recorded in the repository, and the verification
script regenerates and checks a random sample of the proofs. For every $z_0\ge3$ and both $n$ the
certificate took less CPU time than the stage-1 search itself (Tables~\ref{tab:26} and~\ref{tab:28}).

\paragraph{Complete replay.} The certificate-only mode of the verification script
(\texttt{--certify-all}) has been run to completion. It rebuilt every stage-1 cube formula and every
stage-2 formula of both $n$ from the committed survivor lists, solved each with CaDiCaL, checked each proof
with \texttt{drat-trim} and deleted it. Its compacted records are in the repository; they contain every
cube and every pair, all UNSAT with verified proofs and with the CNF hashes of the original records, and
the default run of the script compares them with the original records.

\paragraph{What the proof rests on.} This proof of $\gamma(Q_{26})>13$ and $\gamma(Q_{28})>14$ follows from Proposition~\ref{prop:complete},
applied for $n=26$ and for $n=28$ with $\mathcal L$ the respective survivor list; with the upper bounds
of~\cite{OW,OEIS} for $n=26$ and of~\cite{LMR} and Section~\ref{sec:valid} for $n=28$ it gives the two values. Its correctness depends on
Lemmas~\ref{lem:relax} and~\ref{lem:sym} and Proposition~\ref{prop:complete}, which are proved above;
on the two CNF encoders (\texttt{relax\_cnf} in \texttt{code/refcheck.py}, about 30 lines using the
cardinality encodings of PySAT~\cite{PySAT}, and \texttt{build} in \texttt{code/sat\_place.py}, about 40
lines); on the short enumeration of cube orbit representatives and its check that their
orbits cover all $16^T$ cubes; and on \texttt{drat-trim}. It does not depend on the correctness of the
two search programs, which serve only to produce the lists $\mathcal L$; in particular it does not depend
on the cloud computations. As a check that the encoders are not too strong, every listed pair, for both
$n$, satisfies $F_{z_0}$ without the exclusion clauses, the two known $14$-queen dominating sets of
$Q_{26}$ satisfy the stage-2 encoding for $g=14$, and the $15$-queen dominating set of $Q_{28}$ below
satisfies it for $g=15$.

\subsection{Validation and independent checks}\label{sec:valid}

\paragraph{Known values.} Table~\ref{tab:valid} shows the pipeline for $g=n/2$ and even $n\le18$. The
numbers of $n/2$-dominating sets up to the dihedral symmetries agree with the
literature~\cite{Bird,RB}, and for $n=8,14,16$ no $n/2$-set exists. The recorded runs for $n=20,22,24$
($\clpairsrecTwenty$, $\clpairsrecTwentyTwo$ and $\clpairsrecTwentyFour$ feasible pairs) found no
$n/2$-set, in agreement with~\cite{Bird}; the verification script reruns $n=20,22$ in its full mode.

\begin{table}[ht]\centering
\begin{tabular}{lrrrrrrrrrrrrr}\toprule
$n$ & 4&6&8&10&12&14&16&18&20&22&24&26&28\\\midrule
number of $n/2$-sets up to symmetry & \clvalFour&\clvalSix&\clvalEight&\clvalTen&\clvalTwelve&\clvalFourteen&\clvalSixteen&\clvalEighteen&0&0&0&\textbf{0}&\textbf{0}\\
\bottomrule\end{tabular}
\caption{Numbers of dominating sets of size $n/2$ of $Q_n$ up to the dihedral group, as found by the
pipeline. The values for $n\le 24$ agree with~\cite{Bird,RB}; those for $n=26,28$ are part of Theorem~\ref{thm:even}.}\label{tab:valid}
\end{table}

All $n/2$-sets in Table~\ref{tab:valid} with $n>4$ are monochromatic. To test the pipeline on
bichromatic sets, we also ran it with $g=\gamma(Q_n)=n/2+1$ for $n=8,14,16$, where minimum dominating
sets are plentiful and mostly bichromatic. Stage~2 examined $\clpairsgpEight$, $\clpairsgpFourteen$ and
$\clpairsgpSixteen$ feasible pairs and found $\clgpEight$, $\clgpFourteen$ and $\clgpSixteen$ classes. These
agree with~\cite{RB}, and with~\cite{Bird} for $n=8,14$; for $n=16$ Bird lists $43$ classes, which
Rostami and Bright corrected to $371$.

\paragraph{Second implementations.} Stage~1 was reimplemented separately. The second program uses
another decision order, breadth-first augmenting paths, only bound~(M), another exact cover algorithm
and another canonical form. For every $n\le\clrefCompareMaxN$ and for $n=26$ the two programs produce
the same set of orbits of feasible pairs; for $n=26$ the second program needed $\clvNodes$ nodes and
$\clvCpu$\,s. For $n\le\clbruteMaxN$ both also agree with a test of every pair $(A,B)$, without pruning
or symmetry. Stage~2 has the SAT check described above as its second implementation.

For $n=28$ the second implementations were run only in part, since the certificates make the lower
bound independent of all search programs. The second stage-1 program was run on every part with
$z_0\le5$, where it finds the same orbits as stage~1 (the two single-colour pairs and nothing else), and
on $\clvPartsSixXXVIII$ of the $4\,800$ parts with $z_0=6$, where its $\clvPairsSixXXVIII$ pairs are all among
those found by stage~1; it needed $\clvNodesXXVIII$ nodes and $\clvCpuXXVIII$\,s. It was not run for
$z_0=7$. The branch-and-bound search of stage~2 was run on the pairs with $z_0\in\{1,6\}$, as described in
Section~\ref{sec:comp}.

\paragraph{Independent referee checks.} An independent AI referee, not involved in writing the search
programs, reviewed the proofs of Section~\ref{sec:relax} and the two stage-1 programs. It also wrote
the program \texttt{code/refcheck.py}, which uses only SAT solving and shares no code with the search
programs. This program enumerates all feasible pairs by incremental SAT solving with orbit-blocking clauses and finds the same
orbit sets as stage~1 for every even $n\le\clrefCompareMaxN$ and every $z_0$. It runs a complete
independent pipeline (SAT enumeration of pairs, then SAT enumeration of all dominating sets inside each
region), which reproduces the class counts above for $n\le\clrefPipeMaxN$ and for $(n,g)=(8,5)$. It also
enumerates all $g$-dominating sets directly, without the relaxation, in the cases with
$n\le\clrefDirectMaxN$, again with the same counts. The referee also proposed the stage-1 certificate of
Section~\ref{sec:cert}; the same certificate is produced in the verification run for $n=16$ and $n=18$.

\paragraph{External review.} An external AI review (ChatGPT Pro) of the code, which also regenerated all
$15$ base formulas of the stage-1 certificates and all $1\,528$ (for $n=26$) and $2\,600$ (for $n=28$) cube
formulas from the committed survivor lists and found their SHA-256 hashes equal to the recorded ones,
found three defects, now corrected, none of which affected the claimed values. When resumed, the
certificate driver reused every cube already recorded in its output file without checking that the file
was made for the same formula (the same $n$, $g$, $z_0$, $T$ and base formula) or that the recorded
formula hash matched, so that a rerun on a different, satisfiable formula could be reported as
certified. Every certificate reported here was computed with one survivor list and one set of
arguments, and each record's formula hash is computed from the exact text given to the solver. For
$n=28$, $z_0=7$ the run was stopped once, after $292$ of the $1\,072$ cubes, and resumed with the same
arguments and the same, unchanged survivor list (only the number of parallel processes changed); the
regenerated hashes show that every record belongs to the formula it is filed under. The driver now
compares the header and a freshly rebuilt base formula before reusing anything, rebuilds the formula of
every reused cube and compares its hash, requires exactly the expected set of cubes, and solves failed,
interrupted or mismatched cubes again. A regression test, run by the verification script, includes the
reviewer's example ($n=4$, $g=2$, $z_0=0$, $T=1$); the resume test of the cloud driver was tightened in the
same way. The pinned \texttt{drat-trim} did not compile under GCC~14 (an implicit declaration of
\texttt{getc\_unlocked}) and is now built with \texttt{-D\_DEFAULT\_SOURCE}. Finally, an earlier version of
this paper stated $\gamma(Q_n)\in\{\lceil n/2\rceil,\lceil n/2\rceil+1\}$ for all $n\le120$, omitting the
exceptions $n=3,11$. The review's main suggestion, a verification mode that rebuilds every certificate
formula of both stages from the survivor lists alone, solves it and checks the proof without rerunning
the searches, is implemented as \texttt{verify.py --certify-all} and has been run to completion.

\paragraph{Upper bounds.} The verification script checks that Kamenetsky's $14$-queen set and the
independent $14$-queen set of \"Osterg\aa rd and Weakley dominate $Q_{26}$, and that their $14$-queen
set of Corollary~\ref{cor:oeis} dominates $Q_{27}$. For $n=28$ we found a $15$-queen dominating set by
simulated annealing; it is in the repository, and the script checks it. (The value $i(Q_{28})=15$
of~\cite{LMR} already gives $\gamma(Q_{28})\le15$.) The script also checks the sets used for $n=29,30,31$
in the proof of Corollary~\ref{cor:oeis}.

\subsection{Comparison with the box method}\label{sec:box}

The relaxation is much slower than the box method: for $n=28$ its stage~1 took $\clhStageOneXXVIII$ CPU
hours and its stage-1 certificate $\clhCertXXVIII$, against well under one CPU hour for the frame method
(Table~\ref{tab:even}). Its value is its independence. It keeps all $s$ chosen empty rows and columns, not
only the outermost ones, records only which diagonals of each colour must be occupied, and places the
queens in a second stage; it shares neither the reduction nor any code with the frame method or
with~\cite{HC}. For $n=26$ and $n=28$ the two methods agree.

\section{Remarks}

For even $n$ and $k=n/2$ the identities leave no slack when the box is not square, and the frame method
is fast: under two CPU hours for $n=36$ and about six for $n=44$, including proof checking, with the
square boxes of deficit vector $0$ taking most of the time. The cost grows by a factor of roughly $1.5$
per step of $2$ in $n$, so somewhat larger even boards appear to be within reach of the same code; the even
values from $n=48$ on remain open in the certified literature. For odd $n$ and $k=(n+1)/2$ there are two
units of slack in each side identity and up to four in the border identity; the cases with deficit vector
$0$ and an almost square box, where the $18$ queens would be pairwise non-attacking, account for about
$40\%$ of the time for $n=35$, and the hardest single case took about an hour. Two further sound
constraints that we tried on such cases, a colour balance between the diagonals and Weakley's moment
identities~\cite{Weakley2022} taken modulo small integers, did not help. The odd values of $n<120$ that
remain open, $47$, $51$, $59$, $63$, $67$, $75$, $79$, $87$, $95$, $103$, $111$ and $119$ (by~\cite{OW}
and the sets of~\cite{Neuhaus}), are beyond the present computation without new ideas.

The relaxation of Section~\ref{sec:relax} keeps only the line structure of the squares that must be
covered diagonally, yet it is strong enough that stage~1 leaves only $\clpairsTotal$ candidate pairs for
$n=26$ and $\clpairsTotalXXVIII$ for $n=28$. Its cost grows quickly: from $n=26$ to $n=28$ the stage-1
search grew from $\clhStageOne$ to $\clhStageOneXXVIII$ CPU hours (part of the latter on slower cores),
the number of pairs by a factor of about $11$, and the stage-1 certificate from $\clhCert$ to
$\clhCertXXVIII$ CPU hours.

\section*{Reproducibility}
The repository\footnote{\repo} contains, for the frame method, the case enumeration, the encoder, the
drivers and checkers, the records of every case for $n=26,28,32,34,35,36,40,42,44,46$ (one JSON line per case or
cube with the SHA-256 of the formula, the verdict, the checker's status and the CPU times), the records
of the validation runs, the code and records of the cross-check, and the Lean sources; and, for the
relaxation, the C sources of both stages and of the second stage-1 program, the CNF encoders, the
referee's checks, the driver used for the cloud runs, and for $n=26$ and $n=28$ the survivor lists,
per-part SHA-256 manifests, the logs of the searches, the per-pair SAT records, the per-cube records of
the stage-1 certificates and the records of the complete replay. The script \texttt{scripts/verify.py}
rebuilds the programs and, in about an hour on three cores, reruns the validation of the relaxation for
small $n$, the referee's checks and the stage-1 certificate for $n=16,18$, the tests of the frame
method, and seeded random samples of the computations; it checks every record set against its manifest or
against the case list rebuilt from first principles, rebuilds the formulas of a sample of records and
compares their hashes, checks the Lean data files against the records, the upper bounds, and the
records of the cross-check. Every number quoted in this paper is generated from a file of claims that
the script compares with the computed values, and each of fifteen altered copies of the records must
make it fail. Optional modes rebuild every formula hash of the frame records (\texttt{--frame-rehash-all}),
build the Lean formalisation and check its axioms (\texttt{--lean}), rerun the whole $n=26$ relaxation
(\texttt{--full}) or a larger part of $n=28$ (\texttt{--heavy28}), and replay every certificate formula of
the relaxation (\texttt{--certify-all}, about $45$ CPU hours). The DRAT proofs themselves (about
$\clproofGBXXXV$\,GB for $n=35$, and $25$ and $182$\,GB for the relaxation certificates for $n=26$ and
$n=28$) are not published; they are regenerated by solving the recorded formulas again.

\section*{Declaration of AI-generated research and authorship}
This manuscript is the product of an AI-driven research process. During a broader investigation of
open problems, initiated by the human author, AI systems identified the problems, devised the methods,
wrote and ran the code for the computations, wrote the Lean formalisation, and wrote this manuscript. The
frame/deficit case split was first proposed in an earlier, uncertified attempt by Claude Fable~5.2
(Claude for web), run by the author; it was re-derived, proved and reimplemented here, and compared with
the logs of that attempt only afterwards (the case lists for $n=28,30,32$ agree). The line relaxation of Section~\ref{sec:relax} was devised first, when the AI system believed
$\gamma(Q_{26})$ and $\gamma(Q_{28})$ to be open: its literature search missed~\cite{HC}
and~\cite{Neuhaus}, and an earlier version of this paper and of the OEIS entry presented those values as
new. This was corrected when the prior work was pointed out. For $n=35$ and $n=40,\dots,46$ the AI system then
searched the literature, preprint servers, code repositories and the OEIS history; it found no statement
of $\gamma(Q_{35})$, and for $n=40,\dots,46$ only the uncertified claims of~\cite{Neuhaus}. Such a search
cannot be exhaustive. AI systems produced the results and their presentation, including
the mathematical exposition, the computations and the organisation and writing of the text; the human
author directed the AI systems but wrote no part of the manuscript. The human author also launched the
main cloud computation for $n=28$, using commands prepared by the AI system. The system was Claude
Opus~5.5 (Anthropic), used through Claude Code.

The computational claims are reproduced by \texttt{scripts/verify.py}. At the time of writing, the
mathematics, the code and the formalisation have been checked only by AI systems and by computer
verification. These checks include an adversarial review by an independent AI referee, who re-derived
the proofs of Section~\ref{sec:relax}, read the search programs, wrote the independent SAT-based checks of
Section~\ref{sec:valid} and the stage-1 certificate of Section~\ref{sec:cert}; an external AI review of the
code of the relaxation (ChatGPT Pro), whose findings are corrected (Section~\ref{sec:valid}); the Lean
formalisation of the frame method; and the separately written cross-check of Section~\ref{sec:xcheck}. No
independent human expert has reviewed the work. The human author has not read this manuscript or checked
its arguments. The author takes responsibility for the accuracy of this disclosure.

\raggedright

\end{document}

%% file: claims.tex
\newcommand{\clDate}{November 21, 2026}

\newcommand{\clcadicalVersion}{3.1.0}

\newcommand{\clpairsTotal}{10{,}888}
\newcommand{\clpairsSix}{10{,}887}
\newcommand{\clsurvSha}{58068a1dd390e350}
\newcommand{\clvNodes}{31{,}191{,}558{,}503}
\newcommand{\clvCpu}{15{,}019}
\newcommand{\clsatSolve}{1137}
\newcommand{\clsatCheck}{1498}
\newcommand{\clsatMonoSolve}{221}
\newcommand{\clsatMonoCheck}{408}
\newcommand{\clsatOtherMax}{3}
\newcommand{\clhStageOne}{7.0}
\newcommand{\clhStageTwo}{2.6}

\newcommand{\clhCert}{2.0}
\newcommand{\clcertProofGB}{25}
\newcommand{\clcubesSix}{1072}
\newcommand{\clcubesSmall}{76}

\newcommand{\clbruteMaxN}{12}
\newcommand{\clrefCompareMaxN}{18}
\newcommand{\clrefPipeMaxN}{12}
\newcommand{\clrefDirectMaxN}{10}
\newcommand{\clpairsTotalXXVIII}{118{,}765}
\newcommand{\clpairsSevenXXVIII}{118{,}662}
\newcommand{\clpairsSixXXVIII}{101}
\newcommand{\clsurvShaXXVIII}{7bad471036c300f2}
\newcommand{\clpartsXXVIII}{16{,}800}
\newcommand{\clcloudPartsXXVIII}{7457}

\newcommand{\clsatSolveXXVIII}{21{,}985}
\newcommand{\clsatCheckXXVIII}{24{,}017}
\newcommand{\clsatMonoSolveXXVIII}{1458}
\newcommand{\clsatMonoCheckXXVIII}{4452}
\newcommand{\clsatOtherMaxXXVIII}{32}
\newcommand{\clhStageOneXXVIII}{83.1}

\newcommand{\clhCertXXVIII}{26.5}

\newcommand{\clcertProofGBXXVIII}{182}
\newcommand{\clcertMaxProofGBXXVIII}{1.26}
\newcommand{\clclausesSevenXXVIII}{477{,}629}
\newcommand{\clvPartsSixXXVIII}{1549}
\newcommand{\clvPairsSixXXVIII}{90}
\newcommand{\clvNodesXXVIII}{38{,}258{,}356{,}242}
\newcommand{\clvCpuXXVIII}{15{,}066}
\newcommand{\clplacePairsXXVIII}{102}
\newcommand{\clplaceCpuXXVIII}{1501}

\newcommand{\clframesXXXV}{5050}
\newcommand{\clcasesXXXV}{128{,}941}

\newcommand{\clrefUnsplitXXXV}{508}
\newcommand{\clrefSplitXXXV}{77}
\newcommand{\clsecondLayerXXXV}{1}
\newcommand{\clcubesXXXV}{1755}
\newcommand{\cltimeoutRecXXXV}{8}
\newcommand{\clphaseOneCasesXXXV}{115{,}601}
\newcommand{\clphaseOneSolveXXXV}{16.4}
\newcommand{\clphaseOneCheckXXXV}{9.3}
\newcommand{\clphaseTwoCasesXXXV}{12{,}755}
\newcommand{\clphaseTwoSolveXXXV}{15.2}
\newcommand{\clphaseTwoCheckXXXV}{7.6}
\newcommand{\clphaseThreeCasesXXXV}{585}
\newcommand{\clphaseThreeSolveXXXV}{21.5}
\newcommand{\clphaseThreeCheckXXXV}{10.7}
\newcommand{\clhSolveXXXV}{53.1}
\newcommand{\clhCheckXXXV}{27.6}
\newcommand{\clproofGBXXXV}{232}
\newcommand{\clmaxProofGBXXXV}{1.25}
\newcommand{\clmaxPlainXXXV}{368}
\newcommand{\clmaxCaseXXXV}{3804}
\newcommand{\clrehashSample}{2000}

\newcommand{\clrehashAllXXXV}{130{,}111}

\newcommand{\clleanTheorems}{116}
\newcommand{\clleanPieces}{343}
\newcommand{\clxKmMaxN}{35}
\newcommand{\clxKmCasesXXXV}{330}
\newcommand{\clxAllThirteenCases}{5103}
\newcommand{\clxAllThirteenSat}{26}
\newcommand{\clxAllFifteen}{7916}
\newcommand{\clxHardCases}{585}
\newcommand{\clxSampleCases}{2200}
\newcommand{\clxHardSplit}{14}
\newcommand{\clxHardLeaves}{795}
\newcommand{\clxHardRehash}{809}
\newcommand{\clxHardCpuH}{76.5}
\newcommand{\clxSampleCpu}{50{,}142}
\newcommand{\clrowZa}{$(0,13)$ & 792\,319 & 1 & 0 & 9\,367\,246\,608 & 7132 & 0 & 76 & 3\\}
\newcommand{\clrowZb}{$(1,12)$ & 3\,426\,552 & 0 & 0 & -- & -- & -- & 76 & 3\\}
\newcommand{\clrowZc}{$(2,11)$ & 15\,749\,727 & 0 & 5 & -- & -- & -- & 76 & 5\\}
\newcommand{\clrowZd}{$(3,10)$ & 75\,767\,491 & 0 & 27 & -- & -- & -- & 76 & 15\\}
\newcommand{\clrowZe}{$(4,9)$ & 546\,916\,450 & 0 & 256 & -- & -- & -- & 76 & 71\\}
\newcommand{\clrowZf}{$(5,8)$ & 4\,296\,637\,439 & 0 & 2416 & -- & -- & -- & 76 & 426\\}
\newcommand{\clrowZg}{$(6,7)$ & 29\,237\,608\,861 & 10\,887 & 22\,318 & 3\,408\,018\,489 & 2147 & 0 & 1072 & 6719\\}
\newcommand{\clrowYa}{$(0,14)$ & 1\,344\,512 & 1 & 0 & 76 & 3 & 5910\\}
\newcommand{\clrowYb}{$(1,13)$ & 4\,224\,030 & 1 & 0 & 76 & 3 & 0\\}
\newcommand{\clrowYc}{$(2,12)$ & 21\,160\,768 & 0 & 5 & 76 & 6 & --\\}
\newcommand{\clrowYd}{$(3,11)$ & 125\,674\,586 & 0 & 33 & 76 & 19 & --\\}
\newcommand{\clrowYe}{$(4,10)$ & 998\,940\,852 & 0 & 313 & 76 & 86 & --\\}
\newcommand{\clrowYf}{$(5,9)$ & 8\,199\,312\,979 & 0 & 3536 & 76 & 483 & --\\}
\newcommand{\clrowYg}{$(6,8)$ & 64\,418\,002\,306 & 101 & 46\,991 & 1072 & 5655 & 21\\}
\newcommand{\clrowYh}{$(7,7)$ & 251\,094\,656\,771 & 118\,662 & 248\,194 & 1072 & 88\,999 & 40\,071\\}
\newcommand{\clvalFour}{3}
\newcommand{\clvalSix}{1}
\newcommand{\clvalEight}{0}
\newcommand{\clvalTen}{1}
\newcommand{\clvalTwelve}{1}
\newcommand{\clvalFourteen}{0}
\newcommand{\clvalSixteen}{0}
\newcommand{\clvalEighteen}{2}
\newcommand{\clpairsrecTwenty}{23{,}888}
\newcommand{\clpairsrecTwentyTwo}{5087}
\newcommand{\clpairsrecTwentyFour}{56{,}957}
\newcommand{\clpairsgpEight}{871}
\newcommand{\clpairsgpFourteen}{571{,}200}
\newcommand{\clpairsgpSixteen}{555{,}156}
\newcommand{\clgpEight}{638}
\newcommand{\clgpFourteen}{588}
\newcommand{\clgpSixteen}{371}
\newcommand{\clrowFa}{26 & 13 & 1596 & 5663 & 413 & 549 & 0.59 & 17.8\\}
\newcommand{\clrowFb}{28 & 14 & 2080 & 7300 & 652 & 787 & 0.93 & 17.8\\}
\newcommand{\clrowFc}{32 & 16 & 3321 & 11\,466 & 1597 & 1559 & 2.12 & 29.6\\}
\newcommand{\clrowFd}{34 & 17 & 4095 & 14\,049 & 2548 & 2193 & 3.06 & 81.1\\}
\newcommand{\clrowFe}{36 & 18 & 5050 & 17\,205 & 3604 & 2927 & 4.32 & 57.5\\}
\newcommand{\clrowFg}{40 & 20 & 7381 & 24\,871 & 7892 & 5395 & 8.15 & 84.8\\}
\newcommand{\clrowFh}{42 & 21 & 8778 & 29\,447 & 11\,299 & 7154 & 10.85 & 132.7\\}
\newcommand{\clrowFi}{44 & 22 & 10\,440 & 34\,854 & 13\,243 & 8772 & 14.46 & 119.1\\}
\newcommand{\clrowFj}{46 & 23 & 12\,246 & 40\,728 & 10\,009 & 7724 & 18.55 & 135.3\\}
\newcommand{\clrowFf}{35 & 17 & 330 & 330 & 13 & 36 & 0.01 & 0.1\\}